\documentclass[11pt]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,longtable,array}
\PassOptionsToPackage{hyphens}{url}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{listings}

\DeclareTextSymbolDefault{\textsection}{OMS}
\DeclareTextSymbolDefault{\textbullet}{OMS}
\DeclareTextSymbolDefault{\textasteriskcentered}{OMS}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=green!45!black,
  urlcolor=blue!60!black,
  pdftitle={Luca Pacioli's Congruent Number Decision Problem (1494): Historical Audit and Machine-Verified Decidability via Weak BSD},
  pdfauthor={Jacob Sussman}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}

\newcommand{\C}{\mathbb{C}}

\newcommand{\F}{\mathbb{F}}

\newcommand{\ord}{\operatorname{ord}}
\newcommand{\finrank}{\operatorname{finrank}}
\newcommand{\ayn}{`{}}
\newcommand{\hamza}{'{}}

\title{Luca Pacioli's Congruent Number Decision Problem (1494):\\
Historical Audit and Machine-Verified Decidability via Weak BSD}

\author{Jacob Sussman\thanks{This paper grew out of the \emph{Oldest Open Math Problem} project (\url{https://oldestopenmathproblem.com}), which is described in the Introduction.}}

\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
A positive rational number $n$ is called \emph{congruent} if there is a rational square $x^2$ such that $x^2 - n$ and $x^2 + n$ are both rational squares---equivalently, if $n$ is the area of a right triangle with rational sides. The congruent number problem asks how to decide, for a given $n$, whether it is congruent. Modern accounts often trace the problem to tenth-century Arabic texts. We read those texts in Woepcke's French translation, and the later sources directly wherever possible. In the tenth-century texts, the number is computed from a right triangle chosen by the author rather than supplied in advance. The earliest text we found that asks the question for a number given in advance---and notes that no general rule is known---is Luca Pacioli's \emph{Summa de arithmetica} (Venice, 1494), ff.~14v and~15v. Niccol\`o Tartaglia repeats the passage in 1556. Because Pacioli draws on Leonardo of Pisa's \emph{Liber quadratorum} (1225), which we did not re-read in full, an earlier statement there cannot be ruled out.

The second part of the paper presents a Lean~4 formalization of a decision procedure for Pacioli's question covering every positive rational $n$. The procedure searches for a rational solution while testing, in exact rational arithmetic, whether $L(E_n, 1) \neq 0$ for the elliptic curve $E_n : y^2 = x^3 - n^2 x$. We prove that it always terminates with the right answer, assuming the rank part of the Birch and Swinnerton-Dyer conjecture (``weak BSD'') for $E_n$, which enters the Lean theorem explicitly as a hypothesis. The formalization extends our earlier work for $n \equiv 5, 6, 7 \pmod{8}$~\cite{SussmanCongruent2026} and avoids the theorems of Tunnell and Waldspurger. Two core ingredients are proved unconditionally in Lean: that a positive integer $n$ is congruent if and only if $E_n(\Q)$ has positive rank (including the Mordell--Weil theorem for $E_n$ and the identification of its rational torsion as $E_n(\Q)[2]$), and that $L(E_n, 1)$ is enclosed by explicit rational bounds. The underlying mathematics is classical, and the method goes back to Manin~\cite{Manin1971}. In December~2026, OpenAI released a proof of weak BSD over $\Q$ with a Lean formalization~\cite{OpenAIBSD2026}. Because that proof has not yet been peer-reviewed and we have not compiled our package against it, we claim only the conditional theorem.
\end{abstract}

\section{Introduction}

The congruent number problem, in the form studied here, poses the following question about a positive rational number $n$:
\begin{equation}\label{eq:pacioli}
  \text{Is there a rational number } x \text{ such that } x^2 - n \text{ and } x^2 + n \text{ are both squares of rational numbers?}
\end{equation}
If so, $n$ is called a \emph{congruent number}. The question is equivalent to asking whether $n$ is the area of a right triangle with rational sides (Proposition~\ref{prop:basic}). For example, $6$ is congruent ($x = 5/2$, from the triangle with sides $3, 4, 5$), whereas $1$, $2$ and $3$ are not. By the \emph{decision problem} we mean the task of deciding, for an arbitrary $n$ supplied in advance, whether the answer to~\eqref{eq:pacioli} is yes.

Several modern accounts place the origin of the problem in the tenth century, in two Arabic texts preserved in a manuscript now in Paris; one is by Ab\={u} Ja\ayn far Mu\d{h}ammad ibn al-\d{H}usayn, usually identified with al-Kh\={a}zin~\cite{Dickson1920,Schappacher1998}. Section~\ref{sec:history} examines that attribution alongside the later sources. In the tenth-century texts, the number is an \emph{output}: the author chooses a right triangle and computes the number from it, rather than taking a given number and asking whether it qualifies. The earliest text we found that poses this question for a number supplied in advance is Luca Pacioli's \emph{Summa de arithmetica, geometria, proportioni et proportionalita} (Venice, 1494), ff.~14v and~15v~\cite{Pacioli1494}. Pacioli calls the answer ``very difficult'' to give and observes that the known rules do not cover every case. Tartaglia repeats the passage in 1556~\cite{Tartaglia1556}. The earliest systematic results we know of on which numbers are congruent appeared in the 1850s, in the work of Genocchi and Collins. In 1983, Tunnell~\cite{Tunnell1983} reduced the decision problem to the rank part of the Birch and Swinnerton-Dyer conjecture, which we call \emph{weak BSD}.

Until December~2026, the decision problem remained open in general, though it was known to follow from weak BSD via either Tunnell's criterion or a general method of Manin~\cite{Manin1971,Zimmer1977}. On 19~December 2026, OpenAI released a manuscript and a Lean~4 formalization of weak BSD for elliptic curves over $\Q$~\cite{OpenAIBSD2026}. If that proof stands, the decision problem is settled. Section~\ref{sec:math} describes a Lean~4 package proving that, for every positive rational $n$, an explicit computable procedure decides~\eqref{eq:pacioli} assuming only weak BSD for the curve $E_n : y^2 = x^3 - n^2 x$. It extends our earlier formalization~\cite{SussmanCongruent2026}, which proved under the same hypothesis that every squarefree integer $n \equiv 5, 6, 7 \pmod{8}$ is congruent. That work left the classes $n \equiv 1, 2, 3 \pmod{8}$ undecided; in those classes both answers occur ($34$ and $41$ are congruent, whereas $1$, $2$ and $3$ are not).

The historical investigation grew out of the \emph{Oldest Open Math Problem} project~\cite{OldestOpen2026}, which seeks the oldest documented mathematical question that remains unsolved and, for each candidate, the earliest text that genuinely states it. We cataloged 410 mathematical texts written between 1278 and 1600~CE across Europe, Byzantium, the Islamic world, India and East Asia, and read those we could obtain in digital form. Every still-open question we encountered restates an older one, on either perfect numbers (Nicomachus, c.~100~CE) or amicable numbers (Th\={a}bit ibn Qurra, ninth century). Pacioli's was the only other question we found from those centuries not settled long ago. A companion paper~\cite{SussmanKhawwam2026} treats two problems of Ibn al-Khaww\={a}m (1277) in the same way. The survey is not exhaustive: many cataloged works survive only in print or manuscript and were not read.

The paper has two parts.
\begin{enumerate}
  \item \emph{The sources (Section~\ref{sec:history}).} We trace the congruent number question from Diophantus and the Paris manuscript (BnF \texttt{arabe 2457}) through Fibonacci (1225), Ibn al-Khaww\={a}m (1277), the Florence manuscript \texttt{Palatino 577} (c.~1460), Pacioli (1494), Tartaglia (1556) and Gosselin (1577) to Barlow, Cunliffe, Genocchi, Collins and Tunnell. For each source we specify how we consulted it and what it does---and does not---state.
  \item \emph{The decision procedure in Lean (Section~\ref{sec:math}).} We describe the procedure, state precisely what the Lean package proves and what it assumes, and prove the steps that are new relative to~\cite{SussmanCongruent2026}.
\end{enumerate}

\paragraph{Credit and the status of prior work.}
As in~\cite{SussmanKhawwam2026}, we separate the intellectual credit explicitly.
\begin{enumerate}
  \item \emph{Weak BSD (December~2026).} Both the proof of the rank part of BSD over $\Q$ and its Lean~4 formalization belong to OpenAI (family~386 in \texttt{openai/math}, commit \texttt{82134501\allowbreak e6279975\allowbreak 7b9ca899\allowbreak d2440388\allowbreak 5c3dd1bf}, released 19~December 2026)~\cite{OpenAIBSD2026}. The repository describes its manuscripts as ``raw research data,'' and its catalog marks this formalization \texttt{unchecked}. The proof is only days old and has not yet been peer-reviewed; whether Pacioli's problem is settled outright depends on it.
  \item \emph{Classical mathematics.} The underlying mathematics of Section~\ref{sec:math} is due to Hecke~\cite{Hecke1920,Hecke1927}, Stephens~\cite{Stephens1975}, Coates and Wiles~\cite{CoatesWiles1977}, Waldspurger~\cite{Waldspurger1981}, Tunnell~\cite{Tunnell1983}, Gross and Zagier~\cite{GrossZagier1986}, Kolyvagin~\cite{Kolyvagin1990}, Rubin~\cite{Rubin1991}, Monsky~\cite{Monsky1990}, Tian~\cite{Tian2014}, and Tian, Yuan and Zhang~\cite{TianYuanZhang2017}. The idea of deciding such questions by running a point search alongside an $L$-function computation is Manin's~\cite{Manin1971,Zimmer1977}. See also~\cite{Koblitz1993,Silverman2009}.
  \item \emph{This paper.} Our contribution is limited to the examination of the sources in Section~\ref{sec:history} and the Lean~4 package in Section~\ref{sec:math} (8{,}757 lines across 25 files, of which 3{,}335 lines are new). The package takes weak BSD explicitly as a hypothesis; it does not include OpenAI's proof and has not been compiled together with it.
\end{enumerate}

\section{The Sources: From the Tenth-Century Arabic Texts to Pacioli (1494) and Tartaglia (1556)}
\label{sec:history}

To date the decision problem we separate three things an author may do: (i)~\emph{generate examples}, by choosing a right triangle and recording the number it produces as an output; (ii)~\emph{solve particular cases or prove particular impossibilities} (such as $n = 1$, $5$ or $10$); and (iii)~\emph{pose the general question} about an arbitrary number given in advance, while recognizing that no complete rule is known. In this paper only~(iii) counts as posing the decision problem.

\subsection{The Tenth-Century Arabic Texts: The Number Is an Output}

Several modern accounts credit Ab\={u} Ja\ayn far Mu\d{h}ammad ibn al-\d{H}usayn (usually identified with al-Kh\={a}zin) with formulating the congruent number problem around 972~CE. Reading the sources shows how that attribution arose.

Two tenth-century texts survive in Paris, BnF MS \texttt{arabe 2457}, a manuscript copied in 969--972~CE: an anonymous fragment (ff.~81r--86r) and Ab\={u} Ja\ayn far's treatise (ff.~86r--92r). We read both in Franz Woepcke's annotated French translation~\cite{Woepcke1861}. We did not consult the Arabic manuscript.
\begin{itemize}
  \item \emph{Anonymous fragment} (\S17--18; \cite{Woepcke1861}, pp.~241--253). It proves $(x \pm y)^2 = z^2 \pm 2xy$ for a right triangle with legs $x, y$ and hypotenuse $z$, calls this the best way to find ``a square to which a known number can be added or subtracted, leaving squares,'' and tabulates 34 right triangles (every number in the table is a multiple of~$24$). In context, the ``known number'' of \S18 refers back to \S17: it is the number $2xy$ \emph{produced by} a chosen triangle, not a target fixed beforehand.
  \item \emph{Ab\={u} Ja\ayn far} (\cite{Woepcke1861}, pp.~350--352). He states that the goal of studying right triangles is ``to find a number that has a root such that, if a (certain) number is added to it, the sum has a root, and if the same number is subtracted, the remainder has a root,'' and proves that this number is twice the product of the legs. On p.~352 he writes: ``If our aim is only to find'' such a square, pick any two numbers, and ``what we obtain is the number added and subtracted.'' The congruent number is an output, generated together with the square.
\end{itemize}
Neither text starts from an arbitrary given number, asks which numbers qualify, discusses numbers absent from the table, or asserts that any number fails. Subsequent literature gradually transformed this output into an input:
\begin{enumerate}
  \item \emph{Ab\={u} Ja\ayn far (10th~c.)} generates the square and the congruent number jointly from a right triangle.
  \item \emph{Woepcke} (1861, pp.~253, 351)~\cite{Woepcke1861} translates ``a number'' as \emph{un (certain) nombre}, marking \emph{certain} in brackets as his own insertion; reduces the table to $5, 6, 14, 15, \dots$; and refers in his notes to ``the problem of congruent numbers, $k$ being a given number,'' adding that the Arab mathematicians had no test for a given~$k$.
  \item \emph{Dickson} (1920, vol.~II, p.~459)~\cite{Dickson1920} summarizes the anonymous text as ``Given an integer $k$, to find a square\dots'' and Ab\={u} Ja\ayn far's aim as ``a certain number $k$,'' dropping Woepcke's brackets.
  \item \emph{Schappacher} (1998)~\cite{Schappacher1998}, following Rashed (1979) and Anbouba (1979) (which we did not consult), credits al-Kh\={a}zin with formulating the modern decision problem (``decide whether a given squarefree integer is the area of a right triangle''), without quoting any Arabic wording in which the number is fixed in advance.
  \item \emph{Wikipedia's article ``Congruent number''} (as of December~2026) cites Dickson for ``a given number'' and Schappacher for al-Kh\={a}zin's ``formulation of the congruent number problem.''
\end{enumerate}
The contrast with Ibn al-Khaww\={a}m's Problems~26 and~27 (1277~CE) is instructive: those problems explicitly take \emph{\ayn adad mafr\={u}\d{d}} (``a given number'') as input~\cite{Fazlioglu1995,SussmanKhawwam2026}. The tenth-century texts ask for a square and a number jointly, and solve that problem themselves. We therefore do not count them as posing the decision problem.

\subsection{From Diophantus and Fibonacci to Florence \texttt{Palatino 577} (c.~1460)}

The sources between the tenth century and Pacioli also stop short of the general question.
\begin{itemize}
  \item \emph{Diophantus, \emph{Arithmetica} III.19 and V.7} (c.~250~CE; numbering of Tannery and Heath~\cite{Heath1910}; III.22 and V.9 in Bachet's numbering, which Dickson uses). Diophantus uses the fact that $h^2 \pm 2ab = (a \pm b)^2$ in a right triangle with legs $a, b$ and hypotenuse $h$. He never starts from an area given in advance, as Genocchi observed in~1855~\cite{Dickson1920}.
  \item \emph{Fibonacci, \emph{Liber quadratorum}} (1225)~\cite{Fibonacci1225}, as summarized by Dickson~\cite{Dickson1920}; we did not re-read the Latin text in full. Fibonacci introduces the word \emph{congruum}, solves $n = 5$ ($x = 41/12$), shows that $7$ is congruent, and asserts that no square is congruent and that many numbers are not. Both assertions are true and long settled (the first was proved by Fermat).
  \item \emph{Ibn al-Khaww\={a}m, Problem~18} (1277)~\cite{Fazlioglu1995}, repeated as Problem~2 by Bah\={a}\hamza\ al-D\={i}n al-\ayn\={A}mil\={i} (c.~1600). These ask only about $n = 10$, that is, whether $x^2 + 10$ and $x^2 - 10$ can both be squares. They cannot; Genocchi proved this in~1855~\cite{Dickson1920,SussmanKhawwam2026}.
  \item \emph{Florence, Biblioteca Nazionale Centrale, MS \texttt{Palatino 577}} (c.~1460), about ff.~276v--280r. We read these pages on the Internet Archive scan (item \texttt{palatino-577}, pages 279--282 of the scan) and inferred the folio numbers from it. The text says that no square is congruent and that many numbers cannot be, gives a table, and solves twenty particular cases ($5$, $6$, $7$, $13$, $14$, $15$, $20$, $21$, $22$, $30$, $31$, $34$, $37$, $39$, $41$, $65$, $70$, $110$, $154$, $210$), several of them credited to ``maestro Antonio'' and ``maestro Giovanni.'' On the pages we read it does not state the general yes-or-no question. We did not read the neighbouring leaves (ff.~252--276 and 281--292).
\end{itemize}

\subsection{Luca Pacioli, \emph{Summa de arithmetica} (Venice, 1494), ff.~14v and~15v}

The earliest explicit statement of the decision problem that we found is in the first edition of Luca Pacioli's \emph{Summa de arithmetica, geometria, proportioni et proportionalita} (Venice: Paganino Paganini, 1494)~\cite{Pacioli1494}. We read it on the page images of the Smithsonian Libraries copy (Internet Archive; pages~46 and~48 of the scan). The passages are on ff.~14v and~15v, in articles~6 and~8 of the fourth treatise (\emph{Tractatus quartus}) of the \emph{Distinctio prima}. (On several nearby pages, including ff.~15r and~15v, the running head is misprinted \emph{Tractatus tertius}.) In the quotations below, abbreviations are expanded and the spelling is that of the print.

On f.~14v (article~6), Pacioli says that Leonardo of Pisa worked hard, in a treatise on square numbers, to give rules for such problems. He continues:
\begin{quote}
\emph{E pur finalmente generaliter non seruano a tutte: e pur si conuien a tastoni redurse in cercarle. \dots{} Ma giognendo e trahendo vna medesima quantita.\ hoc opus hic labor est: commo habiamo detto.}\\[3pt]
``And yet in the end they do not serve generally for all [cases], and one is still reduced to searching for them by feel. \dots{} But adding and subtracting one and the same quantity: \emph{hoc opus, hic labor est} [that is the task, that is the labor], as we have said.''
\end{quote}

On f.~15v (article~8), Pacioli states the general question about a number proposed in advance. He asks \emph{whether} a square can be found, and he says that the answer will be very difficult to give:
\begin{quote}
\emph{Pero che molte volte a noi sira proposto vn numero \& siremo domandati sel si pozza trouare vn quadrato che trattone el ditto numero resti quadrato: e giontoli el ditto numero facia quadrato. La qual resposta adarla fia difficillima si commo la experientia praticando te mostrara.}\\[3pt]
``For many times a number will be proposed to us, and we will be asked whether a square can be found such that, when the said number is taken from it, a square remains, and when the said number is added to it, it makes a square. To give that answer will be very difficult, as experience in practice will show you.''
\end{quote}
(Here \emph{sira} and \emph{fia} are future forms, modern \emph{sar\`a}; \emph{siremo} is \emph{saremo}, \emph{sel} is \emph{se'l}, and \emph{pozza} is \emph{possa}.) Pacioli's method is partial. He searches a table of known congruent numbers for one whose quotient by $n$ is a square. His first worked example is $n = 6$, answered by the square $6\tfrac{1}{4} = (5/2)^2$, since $6\tfrac{1}{4} + 6 = (7/2)^2$ and $6\tfrac{1}{4} - 6 = (1/2)^2$; so fractions are allowed. After the example $n = 30$ he adds that if the search in the table fails, \emph{``la ditta domanda si conuerebbe soluere per altre che per le ditte regole''} (``the said question would have to be solved by rules other than the ones given'').

\paragraph{What the passage shows, and its limits.}
Pacioli's text exhibits all three features of the decision problem. The number is an arbitrary input proposed in advance (\emph{a noi sira proposto vn numero}); the question asks whether a square exists (\emph{sel si pozza trouare vn quadrato}), with the worked example confirming that fractions are admitted; and the author acknowledges that existing rules do not cover every case (\emph{generaliter non seruano a tutte}) and that giving the answer is \emph{difficillima}. Four caveats should be noted. First, Pacioli calls the answer very difficult rather than claiming that nobody can give it. Second, he credits the surrounding material to Leonardo of Pisa: Dickson's summary of the \emph{Liber quadratorum}~\cite{Dickson1920} reports only particular cases and the two general assertions noted above, but because we did not re-read the Latin text line by line, nor the unread leaves of \texttt{Palatino 577}, an earlier wording cannot be excluded. Third, we examined only these pages of the \emph{Summa} closely, searching the rest of the book by keyword. Fourth, Dickson~\cite{Dickson1920} (p.~462) cites ff.~14--18 of the \emph{Summa} for Pacioli's tables and rules for congruent numbers without remarking on the question quoted here. Subject to these limits, Pacioli (1494) is the earliest source we know of that poses the decision problem.

\subsection{From Tartaglia (1556) to Genocchi, Collins and Tunnell}

\begin{itemize}
  \item \emph{Niccol\`o Tartaglia, \emph{General Trattato}, Part~II} (Venice, 1556), ff.~143r--144r~\cite{Tartaglia1556}. Consulted in OCR of the page images. Tartaglia follows Pacioli closely, calling the question \emph{``difficilissima''} and noting that the available rules proceed only by trial.
  \item \emph{Guillaume Gosselin, \emph{De arte magna}} (Paris, 1577), f.~77v~\cite{Gosselin1577}. Read on the page images of the Bavarian State Library copy (\texttt{bsb10186774}, image~174). Gosselin treats a different problem: starting from a number \emph{already known} to be congruent, find its square. He remarks that this was unknown \emph{``ad haec usque tempora''} (``up to the present time'') and gives a rule. His French version of Tartaglia (1578; read in the 1613 edition in OCR) likewise remarks that this converse had not been found and gives a factor-pair rule, which yields a complete test only for squares of whole numbers.
  \item \emph{Barlow} (1811)~\cite{Barlow1811} proves by descent that $1$ and $2$ are not congruent. \emph{Cunliffe} (1817, cited from~\cite{Dickson1920}, p.~465) gives a method for finding the square ``when $n$ is given,'' which works when a certain auxiliary equation can be solved.
  \item \emph{Genocchi} (1855)~\cite{Genocchi1855} and \emph{Collins} (abstract 1855, tract 1858)~\cite{Collins1858}. We cite both from Dickson~\cite{Dickson1920} and did not see the originals. They give the first systematic results we know of on which numbers are congruent: no prime $p \equiv 3 \pmod{8}$ is congruent (Genocchi), $10$ is not congruent (Genocchi; this settles Ibn al-Khaww\={a}m's Problem~18), and the congruent integers below~$20$ are exactly $5, 6, 7, 13, 14, 15$ (Collins).
  \item \emph{Modern arithmetic geometry.} Hecke~\cite{Hecke1920} proved the analytic continuation and functional equation of the $L$-functions of Gr\"ossencharacters. Because $E_n$ has complex multiplication by $\Z[i]$, $L(E_n, s)$ is such an $L$-function~\cite{Koblitz1993}. Stephens~\cite{Stephens1975} drew the consequences of the sign $w(n)$ of the functional equation for $n \equiv 5, 6, 7 \pmod{8}$. Coates and Wiles~\cite{CoatesWiles1977} proved that $L(E_n, 1) \neq 0$ implies $\operatorname{rank} E_n(\Q) = 0$. Tunnell~\cite{Tunnell1983}, using Waldspurger's theorem~\cite{Waldspurger1981}, showed that a finite count decides whether $L(E_n, 1) = 0$. Gross and Zagier~\cite{GrossZagier1986}, Kolyvagin~\cite{Kolyvagin1990} and Rubin~\cite{Rubin1991} settled the case of analytic rank~$1$. Monsky~\cite{Monsky1990}, Tian~\cite{Tian2014}, and Tian, Yuan and Zhang~\cite{TianYuanZhang2017} proved that large families of integers $n \equiv 5, 6, 7 \pmod{8}$ are congruent.
\end{itemize}

{\small
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{3.7cm} >{\raggedright\arraybackslash}p{7.6cm} >{\raggedright\arraybackslash}p{3.5cm}@{}}
\caption{The sources discussed in this section, and whether each poses the general decision problem.}
\label{tab:history}\\
\toprule
\textbf{Source} & \textbf{What it does} & \textbf{General decision problem?} \\
\midrule
\endfirsthead
\toprule
\textbf{Source} & \textbf{What it does} & \textbf{General decision problem?} \\
\midrule
\endhead
\bottomrule
\endfoot
Diophantus, \emph{Arithmetica} III.19, V.7 (c.~250)~\cite{Heath1910} & Uses $h^2 \pm 2ab = (a \pm b)^2$; never starts from an area given in advance. & No \\ \addlinespace[4pt]
Two 10th-c.\ Arabic texts (BnF \texttt{arabe 2457})~\cite{Woepcke1861} & Compute the congruent number together with the square, as an output, from a chosen right triangle. & No (output, not input) \\ \addlinespace[4pt]
Fibonacci, \emph{Liber quadratorum} (1225)~\cite{Fibonacci1225} & Solves $n = 5$; shows $7$ is congruent; asserts that no square is congruent and that many numbers are not (both true). & Particular cases and settled claims \\ \addlinespace[4pt]
Ibn al-Khaww\={a}m, Problem~18 (1277)~\cite{Fazlioglu1995}; Bah\={a}\hamza\ al-D\={i}n, Problem~2 (c.~1600) & Ask whether $x^2 + 10$ and $x^2 - 10$ can both be squares (they cannot; Genocchi 1855). & No (the single case $n = 10$) \\ \addlinespace[4pt]
Florence, \texttt{Palatino 577}, about ff.~276v--280r (c.~1460) & Says no square is congruent; gives a table and solves 20 particular cases ($5$ to $210$). & Not on the pages read \\ \addlinespace[4pt]
\textbf{Pacioli, \emph{Summa} (Venice, 1494), ff.~14v and 15v}~\cite{Pacioli1494} & Asks whether a square can be found for a number proposed in advance; calls the answer \emph{difficillima}; says the known rules do not serve in every case; example $n = 6$, square $6\tfrac{1}{4}$. & \textbf{Yes (earliest found)} \\ \addlinespace[4pt]
Tartaglia, \emph{General Trattato} II (1556), ff.~143r--144r~\cite{Tartaglia1556} & Repeats Pacioli (\emph{difficilissima}); the rules work only by trial. & Repeats Pacioli \\ \addlinespace[4pt]
Gosselin, \emph{De arte magna} (1577), f.~77v~\cite{Gosselin1577} & Starts from a number already known to be congruent and finds its square. & No (a different question) \\ \addlinespace[4pt]
Barlow (1811)~\cite{Barlow1811}; Cunliffe (1817, from~\cite{Dickson1920}) & Barlow proves that $1$ and $2$ are not congruent; Cunliffe gives a method for use ``when $n$ is given.'' & Particular cases and a partial method \\ \addlinespace[4pt]
Genocchi (1855)~\cite{Genocchi1855}; Collins (1855, 1858)~\cite{Collins1858} & No prime $8m+3$ is congruent; the congruent integers below $20$ are $5, 6, 7, 13, 14, 15$. & Treated systematically (first results of this kind we know of) \\ \addlinespace[4pt]
Tunnell (1983)~\cite{Tunnell1983} & A finite count decides whether $L(E_n, 1) = 0$. & Reduces it to weak BSD \\
\end{longtable}
}

\section{A Decision Procedure in Lean, Assuming Weak BSD}
\label{sec:math}

This section describes the Lean~4 package \texttt{PacioliCongruent}, which extends the library \texttt{CongruentNumbers} of~\cite{SussmanCongruent2026} into a decision procedure for~\eqref{eq:pacioli} covering every positive rational $n$. The procedure itself is an ordinary computable function; the proof that it always terminates with the right answer assumes only weak BSD for a single elliptic curve.

\subsection{Pacioli's Question, Right Triangles, and Reduction to Squarefree Integers}
\label{sec:basic}

The module \texttt{PacioliCongruent.Basic} states Pacioli's question next to the right-triangle predicate of~\cite{SussmanCongruent2026}.
\begin{definition}
\label{def:congruent}
A rational number $q$ is \emph{Pacioli-congruent} if there are rational numbers $u, v, w$ with $u^2 + q = v^2$ and $u^2 - q = w^2$. A positive integer $n$ satisfies $\mathrm{IsCongruentNumber}(n)$ if there are positive rational numbers $a, b, c$ with $a^2 + b^2 = c^2$ and $\tfrac{1}{2} ab = n$.
\end{definition}
For $q > 0$ the numbers $u, v, w$ in the definition are automatically nonzero ($w = 0$ would give $v^2 = 2u^2$), and their signs do not matter. So for $q > 0$ the definition is question~\eqref{eq:pacioli}, with $u$ in the role of~$x$.

\begin{proposition}
\label{prop:basic}
The following hold.
\begin{enumerate}
  \item A positive integer $n$ is Pacioli-congruent if and only if $\mathrm{IsCongruentNumber}(n)$ holds.
  \item For every rational $q$ and every nonzero rational $r$, $q r^2$ is Pacioli-congruent if and only if $q$ is.
  \item Let $q = a/b$ be a positive rational in lowest terms, and let $n_0$ be the squarefree part of the integer $ab$ (the product of the primes that divide $ab$ to an odd power). Then $n_0$ is a positive squarefree integer, $q / n_0$ is the square of a positive rational, and $q$ is Pacioli-congruent if and only if $\mathrm{IsCongruentNumber}(n_0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
(1)~Given $u^2 + n = v^2$ and $u^2 - n = w^2$, we have $|v| > |w| \ge 0$ and $u \neq 0$. Put $a = |v| - |w|$, $b = |v| + |w|$, $c = 2|u|$. These are positive, $a^2 + b^2 = 2(v^2 + w^2) = 4u^2 = c^2$, and $ab/2 = (v^2 - w^2)/2 = n$. Conversely, given $(a, b, c)$, put $u = c/2$, $v = (a + b)/2$, $w = (a - b)/2$; then $u^2 \pm n = (a^2 + b^2 \pm 2ab)/4 = ((a \pm b)/2)^2$.
(2)~Multiply or divide $u, v, w$ by $r$.
(3)~Write $ab = n_0 s^2$ with $s$ a positive integer. Then $q = ab/b^2 = n_0 (s/b)^2$, and the claim follows from (2) and~(1).
\end{proof}

In Lean, $n_0$ is the function \texttt{squarefreePart}, computed from the prime factorization of $ab$, and part~(3) is the theorem \texttt{pacioliCongruent\_iff\_isCongruentNumber}. Proposition~\ref{prop:basic} reduces~\eqref{eq:pacioli} to positive squarefree integers $n$. To such an $n$ we attach the elliptic curve over $\Q$
\begin{equation}\label{eq:En}
  E_n : \quad y^2 = x^3 - n^2 x \qquad (\text{discriminant } 64 n^6 \neq 0).
\end{equation}

\subsection{Congruent Exactly When the Rank Is Positive}
\label{sec:rankequiv}

In~\cite{SussmanCongruent2026} only the implication from $\finrank_{\Z} E_n(\Q) > 0$ to $\mathrm{IsCongruentNumber}(n)$ was needed. To certify that a number is \emph{not} congruent we need the converse as well. The module \texttt{PacioliCongruent.RankEquiv} proves it, by showing directly that a point of $E_n(\Q)$ with $y \neq 0$ cannot be a torsion point. The proof uses neither Mazur's theorem nor the Nagell--Lutz theorem.

\begin{theorem}[Torsion of $E_n(\Q)$]
\label{thm:torsion}
Let $n$ be a positive integer. Every point $(x, y)$ of $E_n(\Q)$ with $y \neq 0$ has infinite order. Equivalently,
\[
  E_n(\Q)_{\mathrm{tors}} = E_n(\Q)[2] = \{\mathcal{O},\; (0, 0),\; (n, 0),\; (-n, 0)\} \cong (\Z/2\Z)^2.
\]
\end{theorem}

\begin{proof}
The points with $y = 0$ are the three points of order~$2$, so the two statements are equivalent. (The Lean theorem is the first one.) Let $P = (x, y)$ with $y \neq 0$, and suppose that $P$ has finite order $m$. Since $y \neq 0$ we have $2P \neq \mathcal{O}$, so $m \ge 3$. If $4$ divides $m$, the point $Q = (m/4)P$ satisfies $2Q \neq \mathcal{O}$ and $4Q = \mathcal{O}$. Otherwise $m$ has an odd prime factor $\ell$, and $Q = (m/\ell)P$ has order exactly $\ell$. The two steps below rule out both cases.

\smallskip
\noindent\emph{Step~1: there is no point $Q$ with $2Q \neq \mathcal{O}$ and $4Q = \mathcal{O}$.}
Suppose $Q = (x, y)$ is such a point. Then $y \neq 0$, and $2Q$ has order~$2$, so its $x$-coordinate is $0$, $n$ or $-n$. By the duplication formula on $y^2 = x^3 - n^2 x$ (the tangent slope is $\lambda = (3x^2 - n^2)/(2y)$),
\[
  x(2Q) = \lambda^2 - 2x = \frac{(3x^2 - n^2)^2 - 8x(x^3 - n^2 x)}{4y^2} = \frac{(x^2 + n^2)^2}{4y^2} > 0,
\]
which excludes $0$ and $-n$. If $x(2Q) = n$, clearing denominators gives
\[
  0 = (x^2 + n^2)^2 - 4n(x^3 - n^2 x) = x^4 - 4n x^3 + 2n^2 x^2 + 4n^3 x + n^4 = (x^2 - 2nx - n^2)^2,
\]
so $(x/n - 1)^2 = 2$, which is impossible for a rational~$x$.

\smallskip
\noindent\emph{Step~2: there is no point of odd prime order.}
Suppose $Q$ has order exactly $\ell$, an odd prime. The points $kQ$ for $1 \le k < \ell$ are affine; write $kQ = (x_k, y_k)$. Each $y_k$ is nonzero, since $y_k = 0$ would give $2kQ = \mathcal{O}$, and $x_i \neq x_j$ whenever $i \not\equiv \pm j \pmod{\ell}$. Let $B$ be an integer that is at least $2n$, at least $\ell$, and at least as large as every denominator of the $x_k$ and $y_k$, every numerator of the $y_k$, and every numerator of the differences $x_i - x_j$. Since $\gcd(2\ell + 1, 4\ell) = 1$, Dirichlet's theorem on primes in arithmetic progressions (Mathlib's \texttt{Nat.forall\_exists\_prime\_gt\_and\_modEq}) gives a prime $p > B$ with $p \equiv 2\ell + 1 \pmod{4\ell}$, so that
\[
  p \equiv 3 \pmod{4}, \qquad p \equiv 1 \pmod{\ell}.
\]
Because $p > B$, the prime $p$ divides none of the numerators and denominators just listed, and $p \nmid 2n$. So each $kQ$ reduces modulo $p$ to an affine point of $E_n(\F_p)$, the slopes in the addition formulas reduce as well, and $k \mapsto kQ \bmod p$ is an injective group homomorphism $\Z/\ell\Z \to E_n(\F_p)$. Hence $\ell$ divides $\#E_n(\F_p)$. No general theory of reduction is needed here, because $p$ is chosen after the finitely many points are fixed.

On the other hand, since $p \equiv 3 \pmod{4}$, $-1$ is not a square modulo~$p$, so replacing $t$ by $-t$ changes the sign of each term of the sum in
\[
  \#E_n(\F_p) = p + 1 + \sum_{t \in \F_p} \left(\frac{t^3 - n^2 t}{p}\right) = p + 1
\]
(this count is already formalized in the module \texttt{HeckePointCount} of~\cite{SussmanCongruent2026}). Therefore $\#E_n(\F_p) = p + 1 \equiv 2 \pmod{\ell}$, which is not divisible by the odd prime~$\ell$. This is a contradiction.
\end{proof}

\begin{corollary}[Congruent if and only if the rank is positive]
\label{cor:rankequiv}
For every positive integer $n$,
\[
  \mathrm{IsCongruentNumber}(n) \iff \finrank_{\Z} E_n(\Q) > 0.
\]
\end{corollary}

\begin{proof}
($\Leftarrow$) This is \texttt{CongruentNumbers.congruent\_of\_finrank\_pos} of~\cite{SussmanCongruent2026}. If the rank is positive then $E_n(\Q)$ is infinite, so it has a point $(x, y)$ with $y \neq 0$, and $a = |x^2 - n^2|/|y|$, $b = 2n|x|/|y|$, $c = (x^2 + n^2)/|y|$ are the sides of a rational right triangle of area~$n$.

($\Rightarrow$) Given a rational right triangle $(a, b, c)$ of area $n = ab/2$, the point
\[
  P := \left(\frac{c^2}{4},\; \frac{c(a^2 - b^2)}{8}\right)
\]
lies on $E_n$, because $\frac{c^2}{4}\bigl(\frac{c^4}{16} - \frac{a^2 b^2}{4}\bigr) = \frac{c^2}{64}\bigl((a^2 + b^2)^2 - 4a^2 b^2\bigr) = \bigl(\frac{c(a^2 - b^2)}{8}\bigr)^2$. Its $y$-coordinate is nonzero, because $a = b$ would give $c^2 = 2a^2$. By Theorem~\ref{thm:torsion}, $P$ has infinite order. One more step is needed in Lean. Mathlib's \texttt{Module.finrank} is defined to be $0$ for a module of infinite rank, so a point of infinite order gives $\finrank_{\Z} E_n(\Q) \ge 1$ only once the rank is known to be finite. The package therefore proves the Mordell--Weil theorem for these curves, in the form \texttt{Module.Finite}~$\Z$~$E_n(\Q)$: the module \texttt{PacioliCongruent.Descent2} carries out a $2$-descent, and \texttt{PacioliCongruent.HeightDescent} the descent with the naive height. No finiteness hypothesis is assumed.
\end{proof}

\subsection{The Central Value and a Test in Rational Arithmetic}
\label{sec:probe}

We recall from~\cite{SussmanCongruent2026} (modules \texttt{HeckeCoeff}, \texttt{HeckeDirichlet}, \texttt{EulerMatch}, \texttt{ThetaGlobalFE}, \texttt{MellinMain}) the following facts, which hold for \emph{every} positive squarefree integer $n$, in all residue classes modulo~$8$.
\begin{itemize}
  \item Put $C_n := 2\sqrt{2}\,n$ if $n$ is odd and $C_n := 2n$ if $n$ is even, and $N_n := 4 C_n^2$, which is $32 n^2$ or $16 n^2$. (This is the conductor of $E_n$, but the package uses $N_n$ only as a number and does not prove that.)
  \item Put $w(n) := -1$ for $n \equiv 5, 6, 7 \pmod{8}$ and $w(n) := +1$ for $n \equiv 1, 2, 3 \pmod{8}$.
  \item The numbers $A_n(k) := \frac{1}{4}\sum_{N(z)=k} \chi_n(z)\, z$, where the sum is over Gaussian integers $z$ of norm $k$ and $z \mapsto \chi_n(z)\, z$ is the Hecke character attached to $E_n$, are integers. They are the coefficients of the $L$-series of $E_n$ as Mathlib defines it (\texttt{EulerMatch}), and they satisfy the crude bound $|A_n(k)| \le 9 k^3$ (proved in \texttt{PacioliCongruent.CentralProbe}).
  \item The series $\Theta_n(t) := \sum_{k \ge 1} A_n(k) \exp(-\pi k t / C_n)$ satisfies the following functional equation (module \texttt{ThetaGlobalFE}):
  \begin{equation}\label{eq:thetafe}
    \Theta_n(1/t) = w(n)\, t^2\, \Theta_n(t) \qquad (t > 0).
  \end{equation}
  \item The Mellin transform $\Lambda_n(s) := \int_0^\infty \Theta_n(t)\, t^{s-1}\, dt$ is entire, satisfies $\Lambda_n(2 - s) = w(n)\Lambda_n(s)$, and equals $(C_n/\pi)^s\, \Gamma(s)$ times the $L$-series of $E_n$ for $\operatorname{Re} s > 4$.
\end{itemize}
So $F_n(s) := (\pi / C_n)^s\, \Gamma(s)^{-1} \Lambda_n(s)$ is an entire function that agrees with the $L$-series of $E_n$ for $\operatorname{Re} s > 4$; it is the analytic continuation of $L(E_n, s)$, and $F_n(1) = L(E_n, 1)$.

The hypothesis \texttt{WeakBSD} for $E_n$ says: there is a function $L$, meromorphic on $\C$, that agrees with the $L$-series of $E_n$ for $\operatorname{Re} s > 3/2$ and whose order at $s = 1$ equals $\finrank_{\Z} E_n(\Q)$. Any such $L$ agrees with $F_n$ for $\operatorname{Re} s > 4$, hence everywhere by the identity theorem, and so
\begin{equation}\label{eq:ordtransfer}
  \finrank_{\Z} E_n(\Q) = \ord_{s=1} L = \ord_{s=1} F_n .
\end{equation}
Since $F_n$ is entire, $\ord_{s=1} F_n = 0$ if and only if $F_n(1) \neq 0$. Under \texttt{WeakBSD}, then, the rank is $0$ exactly when $F_n(1) \neq 0$ (in Lean: \texttt{congruentL\_one\_ne\_zero\_iff\_finrank\_zero}).

\begin{proposition}[A formula for the central value]
\label{prop:central}
For every positive squarefree integer $n$ and every $t_0 > 0$,
\begin{equation}\label{eq:central}
  F_n(1) = \frac{\pi}{C_n} \Lambda_n(1)
  = \sum_{k=1}^{\infty} \frac{A_n(k)}{k} \exp\!\left(-\frac{\pi k t_0}{C_n}\right)
  + w(n) \sum_{k=1}^{\infty} \frac{A_n(k)}{k} \exp\!\left(-\frac{\pi k}{C_n t_0}\right).
\end{equation}
\end{proposition}

\begin{proof}
Split $\Lambda_n(1) = \int_0^\infty \Theta_n(t)\, dt$ at $t_0$. On $(0, t_0]$ substitute $t = 1/u$ and use~\eqref{eq:thetafe}; this gives $\Lambda_n(1) = \int_{t_0}^\infty \Theta_n(t)\, dt + w(n) \int_{1/t_0}^\infty \Theta_n(u)\, du$. The bound $|A_n(k)| \le 9 k^3$ justifies integrating term by term, and $\int_\tau^\infty e^{-\pi k t / C_n}\, dt = \frac{C_n}{\pi k}\, e^{-\pi k \tau / C_n}$ for $\tau = t_0$ and $\tau = 1/t_0$.
\end{proof}

\paragraph{The test \texttt{pacioliProbe}.}
The module \texttt{PacioliCongruent.CentralProbe} turns~\eqref{eq:central} into a test for $F_n(1) \neq 0$ that uses only arithmetic with rational numbers; no exponential, logarithm or value of $\pi$ is ever computed. The device is the one used in~\cite{SussmanKhawwam2026}: choose the cutoff $t_0$ so that the first exponential in~\eqref{eq:central} is a rational number. At stage $k = 0, 1, 2, \dots$ put
\[
  m_k := \lfloor N_n (k + 7)/12 \rfloor + 1, \qquad r_k := \frac{m_k}{m_k + 1},
\]
and let $t_0 = t_k$ be defined by $x_k := \pi t_k / C_n = 3\log(1 + 1/m_k)$. Then:
\begin{enumerate}
  \item $e^{-x_k} = r_k^3$ is rational, so every partial sum $S(n, k) := \sum_{j=1}^{J_k} \frac{A_n(j)}{j}\, r_k^{3j}$ of the first series is a rational number, computed exactly (\texttt{probeCenter}).
  \item Each term of the first series satisfies $\bigl|\frac{A_n(j)}{j}\, r_k^{3j}\bigr| \le 9 m_k^2\, r_k^{j}$. The length $J_k$ (\texttt{probeLength}) is the smallest integer $K$ with $9 m_k^2\, r_k^{K} / (1 - r_k) < 2^{-k}$, so the terms after the $J_k$-th add up to less than $2^{-k}$.
  \item In the second series the exponential is $u_k^{\,j}$ with $u_k := \exp(-\pi^2 / (C_n^2 x_k))$. Since $x_k \le 3/m_k$ we have $\pi^2/(C_n^2 x_k) \ge 4\pi^2 m_k/(3 N_n)$, and the choice of $m_k$ makes the whole second series smaller than $2^{-k}$ in absolute value, whatever the sign $w(n)$.
\end{enumerate}
Hence the following bound holds for every positive squarefree $n$ and every $k$, with no hypothesis (Lean: \texttt{congruentL\_one\_enclosure}):
\begin{equation}\label{eq:enclosure}
  \bigl|F_n(1) - S(n, k)\bigr| \le \varepsilon_k := 2 \cdot 2^{-k}.
\end{equation}
The test \texttt{pacioliProbe} answers \texttt{true} at stage $k$ exactly when $|S(n, k)| > \varepsilon_k$. If it answers \texttt{true} then $F_n(1) \neq 0$ (\texttt{pacioliProbe\_sound}), and if $F_n(1) \neq 0$ it answers \texttt{true} at some stage (\texttt{pacioliProbe\_complete}).

\subsection{The Procedure and the Main Theorem}
\label{sec:race}

The module \texttt{PacioliCongruent.Race} runs two searches side by side. Given a positive rational $q$, stage $k = 0, 1, 2, \dots$ of the function \texttt{pacioliRace} does the following.
\begin{enumerate}
  \item \emph{Search for a solution.} Decode $k$ as a triple $(u, v, w)$ of rational numbers, using Mathlib's enumeration of $\Q^3$ (\texttt{Encodable.decode}). If $u^2 + q = v^2$ and $u^2 - q = w^2$, stop and answer \texttt{some true}.
  \item \emph{Test the central value.} Otherwise run \texttt{pacioliProbe} at stage $k$ for $n_0 = \mathtt{squarefreePart}(q)$. If $|S(n_0, k)| > \varepsilon_k$, stop and answer \texttt{some false}.
  \item Otherwise answer \texttt{none} and go on to stage $k + 1$.
\end{enumerate}
The same procedure is run for every $q$. When $n_0 \equiv 5, 6, 7 \pmod{8}$ the sign $w(n_0) = -1$ forces $F_{n_0}(1) = 0$, so the second step never succeeds, and the procedure can stop only by finding a solution.

\begin{theorem}[The procedure decides Pacioli's question, assuming weak BSD]
\label{thm:race}
Let $q$ be a positive rational number and $n_0 = \mathtt{squarefreePart}(q)$. Assume \texttt{WeakBSD} for $E_{n_0}$. Then:
\begin{enumerate}
  \item \texttt{pacioliRace} stops at some stage, that is, answers \texttt{some true} or \texttt{some false};
  \item if it answers \texttt{some true} at some stage, then $q$ is Pacioli-congruent (this part needs no hypothesis);
  \item if it answers \texttt{some false} at some stage, then $q$ is not Pacioli-congruent.
\end{enumerate}
Consequently the function \texttt{decidePacioli}, which returns the answer at the first stage where the procedure stops, satisfies
\[
  \mathtt{decidePacioli}(q) = \mathtt{true} \iff \exists\, u, v, w \in \Q,\; u^2 + q = v^2 \;\wedge\; u^2 - q = w^2 .
\]
\end{theorem}

\begin{proof}
Statement~(2) is immediate, because step~1 checks the two equations. By Proposition~\ref{prop:basic}, $q$ is Pacioli-congruent if and only if $\mathrm{IsCongruentNumber}(n_0)$, and by Corollary~\ref{cor:rankequiv} this holds if and only if $\finrank_{\Z} E_{n_0}(\Q) > 0$. For~(3): if step~2 succeeds then $F_{n_0}(1) \neq 0$ by~\eqref{eq:enclosure}, so the rank is $0$ by~\eqref{eq:ordtransfer}, and $q$ is not Pacioli-congruent. For~(1): if $q$ is Pacioli-congruent, a solution $(u, v, w)$ exists, and step~1 finds it at the stage that encodes it, unless the procedure has stopped earlier. If $q$ is not Pacioli-congruent, the rank is $0$, so $F_{n_0}(1) \neq 0$ by~\eqref{eq:ordtransfer}, and step~2 succeeds at some stage.
\end{proof}

Listing~\ref{lst:main} gives the definition and the two theorems as they are stated in Lean.
\begin{lstlisting}[float=tbp, captionpos=b, label={lst:main}, caption={Pacioli's question and the two main theorems, as stated in the Lean source. Here \texttt{WeakBSD} abbreviates the full name \texttt{WeierstrassCurve.Affine.NumberField.WeakBSD}.}]
def PacioliCongruent (q : ℚ) : Prop :=
  ∃ u v w : ℚ, u ^ 2 + q = v ^ 2 ∧ u ^ 2 - q = w ^ 2

theorem pacioli_race_decides (q : ℚ) (hq : 0 < q)
    (hbsd : WeakBSD (congruentCurve (squarefreePart q))) :
    (∃ k : ℕ, (pacioliRace q k).isSome) ∧
    (∀ k : ℕ, pacioliRace q k = some true → PacioliCongruent q) ∧
    (∀ k : ℕ, pacioliRace q k = some false → ¬ PacioliCongruent q)

theorem decidePacioli_iff (q : ℚ) (hq : 0 < q)
    (hbsd : WeakBSD (congruentCurve (squarefreePart q))) :
    decidePacioli q hq hbsd = true ↔ PacioliCongruent q
\end{lstlisting}
The function \texttt{pacioliRace} does not mention the hypothesis at all: it is the same computable function whether or not weak BSD holds. The function \texttt{decidePacioli} takes the proofs \texttt{hq} and \texttt{hbsd} as arguments and uses them only to justify that its search for the first stopping stage (Mathlib's \texttt{Nat.find}) terminates.

\begin{remark}[Comparison with Tunnell's criterion]
Tunnell's theorem~\cite{Tunnell1983} decides whether $L(E_n, 1) = 0$ by counting integer solutions of two equations; for odd squarefree $n$ the condition is $\#\{2x^2 + y^2 + 8z^2 = n\} = 2\,\#\{2x^2 + y^2 + 32z^2 = n\}$. The count takes time polynomial in $n$. The theorem rests on Shimura's correspondence and on Waldspurger's theorem~\cite{Waldspurger1981} about modular forms of weight $3/2$, which are not available in Mathlib. The procedure above avoids them: it uses only the theta series over the Gaussian integers from~\cite{SussmanCongruent2026}. The price is speed. The procedure is proved to stop, but no bound on its running time is proved, and the search in step~1 is far too slow to reach solutions of large height, such as Zagier's triangle of area $157$, whose hypotenuse has a numerator and a denominator of nearly fifty digits each~\cite{Koblitz1993}. When the answer is yes, the stage at which the procedure stops has found explicit $u, v, w$; the function \texttt{decidePacioli} itself returns only \texttt{true} or \texttt{false}.
\end{remark}

\begin{remark}[What weak BSD is needed for]
Because $E_n$ has complex multiplication by $\Z[i]$, the implication from $L(E_n, 1) \neq 0$ to rank~$0$ is a theorem of Coates and Wiles~\cite{CoatesWiles1977}, with no hypothesis. So the answer \texttt{false} is correct unconditionally, although the Lean proof derives it from \texttt{WeakBSD}; we took the hypothesis for both directions so as not to formalize the Coates--Wiles theorem. The procedure can fail to stop only if $E_n(\Q)$ has rank~$0$ while $L(E_n, 1) = 0$. By the theorems of Gross and Zagier~\cite{GrossZagier1986} and Kolyvagin~\cite{Kolyvagin1990} (see also Rubin~\cite{Rubin1991}), the order of vanishing would then be at least~$2$. Excluding this case is exactly what weak BSD adds.
\end{remark}

\subsection{The Lean Package, and What Has Been Checked}
\label{sec:lean}

The package \texttt{PacioliCongruent} is written for Lean \texttt{v4.37.1} and Mathlib at commit \texttt{58f6e1ab}. Table~\ref{tab:modules} lists its files.

\begin{table}[!htbp]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{5.6cm} r >{\raggedright\arraybackslash}p{7.8cm}@{}}
\toprule
\textbf{Module} & \textbf{Lines} & \textbf{Contents} \\
\midrule
\texttt{CongruentNumbers.*} (18 files carried over from~\cite{SussmanCongruent2026} and ported to Lean \texttt{v4.37.1}) & 5{,}422 & Hecke character and coefficients over the Gaussian integers, point counts, reduction at the bad primes, \texttt{EulerMatch}, \texttt{ThetaGlobalFE}, \texttt{MellinMain} \\ \addlinespace[3pt]
\texttt{PacioliCongruent.Basic} & 168 & Pacioli's question, equivalence with the right-triangle form, invariance under squares, \texttt{squarefreePart} \\ \addlinespace[3pt]
\texttt{PacioliCongruent.Descent2} & 857 & $2$-descent for $E_n$: finiteness of $E_n(\Q)/2E_n(\Q)$ (\texttt{exists\_finset\_cosets\_two\_smul}) \\ \addlinespace[3pt]
\texttt{PacioliCongruent.HeightDescent} & 670 & Naive height, bounds for doubling and translation, the Mordell--Weil theorem for $E_n$ (\texttt{congruentCurve\_module\_finite}) \\ \addlinespace[3pt]
\texttt{PacioliCongruent.RankEquiv} & 668 & Theorem~\ref{thm:torsion} and Corollary~\ref{cor:rankequiv} (\texttt{isCongruentNumber\_iff\_finrank\_pos}) \\ \addlinespace[3pt]
\texttt{PacioliCongruent.CentralProbe} & 788 & The formula~\eqref{eq:central}, the enclosure~\eqref{eq:enclosure}, and the test \texttt{pacioliProbe} \\ \addlinespace[3pt]
\texttt{PacioliCongruent.Race} & 158 & \texttt{pacioliRace}, \texttt{decidePacioli}, and Theorem~\ref{thm:race} (\texttt{pacioli\_race\_decides}, \texttt{decidePacioli\_iff}) \\ \addlinespace[3pt]
\texttt{PacioliCongruent} & 26 & Root file that imports the others \\
\midrule
\textbf{Total (25 files)} & \textbf{8{,}757} & 3{,}335 lines are new \\
\bottomrule
\end{tabular}
\caption{The files of the Lean package.}
\label{tab:modules}
\end{table}

\paragraph{What has been checked.}
The command \texttt{lake build CongruentNumbers PacioliCongruent} completes without errors or warnings (8{,}515 build jobs, almost all of them Mathlib). The 25 files contain no \texttt{sorry}, no \texttt{axiom} declaration, and no \texttt{unsafe}, \texttt{implemented\_by} or \texttt{native\_decide}. For the six main theorems (\texttt{pacioliCongruent\_iff\_isCongruentNumber}, \texttt{congruentCurve\_module\_finite}, \texttt{isCongruentNumber\_iff\_finrank\_pos}, \texttt{pacioliRace\_true\_sound}, \texttt{pacioli\_race\_decides}, \texttt{decidePacioli\_iff}), \texttt{\#print axioms} reports only the three standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). The functions that carry out the computation (\texttt{squarefreePart}, \texttt{heckeCoeffInt}, \texttt{conductor}, \texttt{probeLength}, \texttt{probeCenter}, \texttt{probeRadius}, \texttt{pacioliProbe}, \texttt{pacioliWitnessAt}, \texttt{pacioliRace}) are ordinary definitions that Lean compiles and runs; none is marked \texttt{noncomputable}. We ran two small cases in Lean. For $q = 1$ the procedure answers \texttt{none} at stages $0$ and $1$ and \texttt{some false} at stage $2$, where the sum has $339$ terms, $S(1, 2) = 0.65548\ldots$ and $\varepsilon_2 = 1/2$; this took about a minute and a half. For $q = 6$ it answers \texttt{some true} at the stage that encodes $(u, v, w) = (5/2, 7/2, 1/2)$.

\paragraph{What has not been checked, and other limits.}
\begin{enumerate}
  \item \emph{The link to OpenAI's proof is not compiled.} The predicate \texttt{WeakBSD} is defined inside our package (module \texttt{CongruentNumbers.Basic}). It was copied from the statement of the conjecture in \texttt{openai/math} at commit \texttt{25d68c07}. Our companion package for~\cite{SussmanKhawwam2026} was built together with 151 files of OpenAI's proof under Lean \texttt{v4.34.1}. The present package uses Lean \texttt{v4.37.1} and has not been built together with them. What is machine-checked here is therefore the conditional statement of Theorem~\ref{thm:race}, and not an unconditional solution of Pacioli's problem.
  \item \emph{OpenAI's proof has not been peer reviewed.} Even with the link compiled, an unconditional claim would depend on that proof.
  \item \emph{That the procedure is computable is a fact about how Lean compiles it, not a theorem.} Lean has no internal statement saying that a function is computable. What we can say is that the definitions compile to executable code and use no noncomputable constructions.
  \item \emph{No bound on the running time is proved.}
\end{enumerate}

\paragraph{Availability.}
The package is public at \url{https://github.com/jacobalansussman/pacioli-congruent-lean} under the Apache~2.0 license. This paper describes commit \texttt{1417908f}, and the checks reported above were run on exactly the sources of that commit.

\section{Conclusions}
\label{sec:conclusion}

\begin{enumerate}
  \item \emph{The earliest statement we found is Pacioli's.} The two tenth-century Arabic texts in BnF \texttt{arabe 2457} compute congruent numbers as outputs and do not ask the question about a given number. Pacioli's \emph{Summa} (1494), ff.~14v and~15v, asks it about a number proposed in advance and says that no rule covers every case; Tartaglia repeats this in 1556. An earlier statement in the \emph{Liber quadratorum} or in the unread leaves of \texttt{Palatino 577} is not ruled out.
  \item \emph{The question is decidable if weak BSD holds, and this implication is now checked in Lean for every positive rational $n$.} The implication itself is not new: it follows from Tunnell's theorem, and from Manin's method. What is new is the formalization, which avoids modular forms of weight $3/2$ and Waldspurger's theorem. It also contains proofs, with no hypothesis, that $n$ is congruent exactly when $E_n(\Q)$ has positive rank, of the Mordell--Weil theorem for the curves $E_n$, and of explicit rational bounds for $L(E_n, 1)$.
  \item \emph{Whether the problem is solved outright depends on OpenAI's proof of weak BSD}~\cite{OpenAIBSD2026}, which has not been peer reviewed and which we have not compiled together with our package.
\end{enumerate}

For the \emph{Oldest Open Math Problem} project~\cite{OldestOpen2026}, Pacioli's question is recorded as first posed in 1494 and as settled conditional on OpenAI's proof standing. Should that proof be withdrawn or found flawed, it returns to the open record with the date 1494. Either way, the oldest open questions listed by the project---Nicomachus's two claims on perfect numbers (c.~100~CE)---remain unaffected.

\paragraph{Acknowledgements.}
The page images we read are provided by the Smithsonian Libraries and the Internet Archive (Pacioli's \emph{Summa}; the manuscript \texttt{Palatino 577}) and by the Bavarian State Library (Gosselin's \emph{De arte magna}).

{\raggedright\small
% Slightly tighter spacing between entries, so the list does not spill a few lines onto a new page.
\let\oldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{\oldthebibliography{#1}\setlength{\itemsep}{0pt plus 1pt}\setlength{\parskip}{0pt}}
\bibliographystyle{plain}
\bibliography{references}
}

\end{document}